\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.22in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={},pdftitle={Canonical multiplication tables for groups with central solvable radical},pdfcreator={},pdfproducer={}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Inn}{Inn}

\DeclareMathOperator{\Rad}{Rad}
\DeclareMathOperator{\Soc}{Soc}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Mat}{Mat}

\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.12em#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\kern.12em#1}}
\title{\bfseries Canonical multiplication tables for groups\\ with central solvable radical}
\author{}
\date{}
\begin{document}
\maketitle
\vspace{-3.5em}
\begin{abstract}
We give a deterministic polynomial-time algorithm that takes a finite
group with central solvable radical in the multiplication-table model
and returns a canonical multiplication table, an isomorphism to that
table, and generators of the automorphism group. There is no bound on
the lengths of the permutation orbits on the simple factors of the
socle of the quotient. We encode the extension by its images in
cyclic coefficient groups. Restriction to Sylow preimages and a
family of generators with polynomially bounded product of orders
give an encoding on logarithmically many points. We then recover a
single canonical extension by choosing bases in quotients of the
coefficient images. The construction extends to abelian radicals
whose indecomposable summands have bounded additive generator
number, and allows additional summands of unbounded additive rank
under a splitting condition. We explain the relation to the general
isomorphism coset algorithm proposed by Qiao and Zhang. Our
canonization algorithm does not invoke that result.
\end{abstract}
\begingroup\small\tableofcontents\endgroup

\section{Introduction}

Consider two tasks for finite groups. In the first, one receives
two multiplication tables and asks for all bijections preserving
the products. In the second, one receives a single table, with no
reference table, and must choose the same output table for every
copy of the group. This paper studies the second task. We retain
enough information to solve the first as well.

A table of order $n$ has underlying set $[n]=\{1,\ldots,n\}$.
We denote the solvable radical of $G$ by $\Rad(G)$, its center by
$Z(G)$ and its socle by $\Soc(G)$. All complexity bounds are
deterministic bit bounds. Logarithms have base two.

\begin{definition}
A canonical table algorithm on an isomorphism-closed class returns a
table $K(G)$ on $[|G|]$ isomorphic to $G$, such that
\[
           K(G)=K(H)\quad\Longleftrightarrow\quad G\simeq H.
\]
Equality on the left is entrywise. A witnessing labeling is any
isomorphism $G\longrightarrow K(G)$. The labeling coset consists
of all witnesses.
\end{definition}

\begin{theorem}[Central radicals]\label{thm:main}
For a group $G$ of order $n$ given by its multiplication table, the
condition $\Rad(G)=Z(G)$ can be recognized in polynomial time.
On this class one can compute a canonical table, a witnessing
labeling and a generating set for $\Aut(G)$ in polynomial time.
\end{theorem}

For equal canonical tables, the inverse of a target labeling composed
with a source labeling gives one isomorphism. Composing on the right
with the source automorphism group describes the entire isomorphism
coset. For unequal tables the answer is empty. Theorem~\ref{thm:main}
also gives an algorithm to count the isomorphisms using standard
permutation group order algorithms \cite{Seress}.

Let $A=\Rad(G)$ and $Q=G/A$. When $A$ is abelian, conjugation makes
$A$ a $Q$-module. Write $d_+(M)$ for the minimum number of generators
of the underlying additive group of a finite module $M$.

\begin{theorem}[Bounded ranks of summands]\label{thm:rank}
Fix a positive integer $r$. The conclusions of
Theorem~\ref{thm:main} hold on the class of groups with abelian
solvable radical $A$ for which every indecomposable summand $M$ of
$A$ as a $Q$-module satisfies $d_+(M)\le r$. The algorithms run in
time $n^{O_r(1)}$, including recognition of the class.
\end{theorem}

The bound is per summand. An arbitrary number of summands can have
different actions, different additive exponents, or both. In the
central case the indecomposables are cyclic groups of prime-power
order with trivial action. We give the central argument first,
since it already accounts for the full difficulty coming from
permutations of the socle factors. Section~\ref{sec:large} gives an
extension with additional summands generated by a bounded number of
elements as modules, of possibly unbounded additive rank.

\subsection{Position among earlier results}

Babai, Codenotti, Grochow and Qiao \cite{BCGQ} used the action
on simple factors and its connection to code equivalence in the
isomorphism problem for groups without nontrivial solvable normal
subgroups. Babai, Codenotti and Qiao \cite{BCQ} obtained a
polynomial-time isomorphism test for this class. Grochow, Johnson
and Levet \cite{GJL} give a parallel test. These results explain
the importance of the small permutation degree of the socle action.

Grochow and Qiao \cite{GQ} developed the extension and cohomology
approach to this problem. Their Theorem~7.1 treats certain products
of perfect groups over an elementary abelian central radical. In
their Open Problem~8.3 they ask about extending the algorithm to
central radicals with $G=\mathrm{Pker}(G)$, where conjugation fixes
each factor of the socle of $Q$ setwise. Our construction allows
the factors to be permuted. Levet \cite{Levet} obtains, among
other results, a parallel isomorphism test of size
$n^{O(\log\log n)}$ for general central radicals. We make no claim
on parallel depth.

The comparison with recent work on general groups is essential.
Qiao and Zhang \cite[Theorem~9.1]{QZ} propose an algorithm computing
the isomorphism coset of \emph{arbitrary} multiplication-table groups
in polynomial time. In particular their stated theorem already
implies the pairwise isomorphism coset conclusion for all the
families in this paper. Zhang, Wang and Zhuang \cite{ZWW} study
applications of their algorithm. We claim no priority for the
decision or isomorphism coset bound. The general coset statement
by itself does not specify a reference table to compare with.
Our method constructs such a table directly on the indicated
classes. Its ingredients include the general canonization theorem
of Schweitzer and Wiebking \cite{SW}, applied to a carefully bounded
set of points.

The fixed quotient problem is useful independently of canonization.
Skresanov \cite[Theorem~1.1]{Sk} gives an algorithm with running
time polynomial in $n^k$ for abelian kernels and a prescribed
quotient isomorphism when the quotient is $k$-generated. We include
a fixed-map construction without this parameter in
Section~\ref{sec:fixed}. It combines the finite module isomorphism
algorithm of Cioc\u{a}nea-Teodorescu \cite{CT} with Skresanov's
finite ring unit algorithm \cite[Theorem~1.6]{Sk}. We also give an
elementary alternative for the bounded-rank coefficient system.
The fixed-map problem and the choice of canonical coordinates
for a moving quotient play different roles throughout.

Another related question concerns the separation of extensions by
a fixed finite list of homomorphism counts. Blanchi
\cite[Theorem~1]{Blanchi} studies such tests for a fixed quotient
and bounded abelian kernel exponent. In our setting the collection
of probes varies with the input. We retain the actual cohomology
images, including their action under quotient relabeling. In
Section~\ref{sec:tuple} we also give a simultaneous construction
for an ordered list of extensions sharing one quotient comparison
and one coefficient comparison.

\subsection{Two sources of large search spaces}

Suppose first that $A$ is central. Let
$S=\Soc(Q)=\prod_{i\in V}T_i$ and $Y=Q/S$. There are at most
$\log_{60} n$ simple factors. Permuting these positions by brute
force can already exceed the desired running time. Moreover,
the action on the quotient does not in general specify a lift
through $A$. For a given extension class $b\in H^2(Q,A)$, a change
of basis of $A$ may replace $b$ by a different class.

Here is how we address both sources of ambiguity.
\begin{enumerate}
\item We retain the full set of images of $b$ under homomorphisms
to each cyclic summand type. There are polynomially many images.
After the quotient is ordered, linear algebra on these sets recovers
a canonical representative up to coefficient automorphisms.
\item Before the quotient is ordered we need an encoding of those
images compatible with permutations of $V$. We take all Sylow
restrictions at the coefficient prime. Each restriction remains
faithful to the individual global class.
\item For a Sylow subgroup $P$ of $Y$ we produce a small family of
generating sets $X$ satisfying
\[
                       \prod_{x\in X}\ord(x)\le n^{O(1)} .
\]
The family respects relabeling of the simple factors. Over a cyclic
coefficient group this bounds the total number of choices for
normalized lifts, even for nonsplit extensions.
\item We record each resulting extension using sets and tuples
built from the positions $V$. Names of extension elements are
constructed recursively and shared. The total description is
polynomial, even though expanding the recursion as a tree could
give exponential size.
\end{enumerate}

A short list of generators chosen using an arbitrary order of $V$
would break invariance. Taking every ordering of $V$ would lose the
complexity bound. The tree construction in
Section~\ref{sec:generators} keeps precisely the local choices
needed for the proof.

\section{Extensions, coordinates and polynomial size}\label{sec:setup}

\subsection{Conventions on tables and linear systems}

We use the following elementary operations freely. Given a list in
a group of order at most $n$, one can find its generated subgroup
by closure and its normal closure by adding conjugates. Commutators
and successive derived subgroups give a solvability test. Every
strict step of a descending chain has index at least two. An element
lies in $\Rad(G)$ exactly when its normal closure is solvable, by
the defining maximality of the radical. Scanning the table gives
$A$. We can test commutativity of $A$, centrality and equality
with $Z(G)$ directly. The quotient $Q$ is obtained by listing the
cosets. It has trivial solvable radical since a solvable normal
subgroup would have solvable preimage.

An abelian group in the table model has the additive presentation
on its elements with relations $[a]+[b]=[a+b]$. These relations
identify the presented group with the given one by inverse maps.
Smith form gives cyclic coordinates, with coordinate maps in both
directions. We can factor each of its invariant factors by trial
division since those numbers are at most $n$. We use the elementary
divisor convention throughout, ordering cyclic primary types by
prime and then exponent.

We also use finite abelian groups whose orders may be much larger
than $n$. They are given by polynomial-size integer presentations.
The polynomial bit bounds for Smith and Hermite reduction, including
the requisite change-of-coordinate operations, are standard
\cite{KB}. To specify how they apply here, consider the simultaneous
congruences
\[
                   Mx=b\pmod{D\ZZ^s}
\]
where $D$ is diagonal with positive diagonal entries. Adjoin
variables $y$ and solve $Mx-Dy=b$ over the integers. Reduce the
solution and the projected kernel generators modulo the coordinate
relations on $x$. Subgroup membership, a preimage, an intersection
of subgroups and a quotient presentation reduce to such operations.
To choose a representative of a coset on a fixed ordered system of
coordinates, use the Hermite basis for the lattice generated by
the subgroup lifts and the coordinate relations. Reduction in its
fundamental parallelepiped with a fixed half-open convention
depends only on the coset and the ordered system.

In our uses there are polynomially many scalar variables and scalar
relations per system, with entries initially of polynomial bit
length. After each operation on a subgroup of a fixed product we
can reduce its generators in that product and discard redundant
generators. At most the binary logarithm of the order of the product
are retained, since each nonredundant addition at least doubles
the subgroup. This convention also avoids growth in iterated
subgroup products used later.

\subsection{Cocycles}

Let $A$ be an abelian normal subgroup. A normalized section
$\sigma:Q\to G$ takes $1$ to $1$. Write each element uniquely as
$a\sigma(x)$ and put
\[
  \sigma(x)\sigma(y)= f(x,y)\sigma(xy),\qquad
  x a=\sigma(x)a\sigma(x)^{-1}.
\]
Using additive notation in $A$, we have
\begin{equation}\label{eq:mult}
        (a,x)(b,y)=(a+x b+f(x,y),xy).
\end{equation}
Associativity is exactly the identity
\[
           f(x,y)+f(xy,z)=x f(y,z)+f(x,yz).
\]
Write $Z^2(Q,A)$ for the solutions vanishing whenever either
argument is $1$. A change of section adds a coboundary
\[
 \delta t(x,y)=t(x)+x t(y)-t(xy),\qquad t(1)=0 .
\]
We write $B^2(Q,A)$ for these coboundaries and $H^2(Q,A)$ for
$Z^2/B^2$. These formulas prove the extension classification
needed here. In particular all the cochains in degrees at most
three have polynomial descriptions. We use normalized representatives
even for restrictions. Standard background is in \cite{Brown,GQ}.

For a fixed identification of two quotients, a map of extensions
over their common $Q$ takes the form
\begin{equation}\label{eq:lift}
       (a,x)\longmapsto (u a+t(x),x),\qquad
                    u f_1-f_2=\delta t ,
\end{equation}
where $u$ is a $Q$-module homomorphism. Indeed restriction to $A_1$
gives $u$, conjugation gives equivariance, and the values on the
section give $t$. Substitution in \eqref{eq:mult} proves the
equation and its converse. The map is an isomorphism precisely
when $u$ is invertible. When the quotient identification varies,
we transport the target action and both arguments of $f_2$ along
the chosen comparison before using this formula.

\section{Coefficient images and canonical rows}\label{sec:images}

For a fixed quotient the class $[f]$ generally depends on the
coordinates chosen in $A$. To encode its orbit we use images with
a single indecomposable target at a time. We give the construction
for modules, so it can be reused after the central case.

\subsection{The invariant}

Fix $Q$ and write
\[
                A=\bigoplus_{i=1}^s M_i^{m_i}.
\]
The $M_i$ are nonzero pairwise nonisomorphic indecomposable
$Q$-modules. Such decompositions exist by splitting finite modules,
and the Krull--Schmidt theorem gives uniqueness of the multiset of
isomorphism types. We recall the argument below. For
$b=[f]\in H^2(Q,A)$ put
\begin{equation}\label{eq:images}
    U_i(b)=\{\lambda_*b: \lambda\in\Hom_Q(A,M_i)\}
                              \subseteq H^2(Q,M_i).
\end{equation}
The subscript on a coefficient map denotes application to the
values of a cochain, which commutes with $\delta$. Each $U_i$ is
an additive subgroup and an $\End_Q(M_i)$-module. A morphism from
$M_j$ to $M_i$ takes $U_j$ into $U_i$. Since cochains, cocycles and
boundaries split in direct sums, $b$ has components
$b_{i1},\ldots,b_{i m_i}$. In particular
\begin{equation}\label{eq:rows}
     U_i(b)=\sum_{j=1}^s\sum_{\ell=1}^{m_j}
                   \Hom_Q(M_j,M_i)_* b_{j\ell}.
\end{equation}

In the central case, take $M_i$ to be the cyclic groups
$C_{p^a}=\ZZ/p^a\ZZ$ occurring in $A$. The cardinality of
$\Hom(A,C_{p^a})$ is at most $|A|$, as is seen by choosing the
images of the cyclic generators of $A$ independently. More generally
if $d_+(M_i)\le r$ then
\[
          |\Hom(A,M_i)|\le |A|^r,\qquad
          |\End(M_i)|\le |M_i|^r .
\]
For the first inequality write the target as a sum of at most $r$
cyclic groups. A generator of order $d$ has at most $d$ possible
images in each cyclic target. The second bound follows by choosing
generator images directly. These lists are obtained by enumeration
of eligible images and a check of equivariance on the table.
Repeated classes in \eqref{eq:images} can be identified by solving
the coboundary equations. There is no enumeration of $H^2(Q,M_i)$.

\subsection{The diagonal quotient of the endomorphism ring}

Write $E_i=\End_Q(M_i)$. Denote its set of nonunits by $J_i$.
We shall use the following facts, including their constructive
content.

\begin{lemma}\label{lem:local}
The set $J_i$ is a two-sided ideal and $D_i=E_i/J_i$ is a division
ring. A composite $M_i\to M_j\to M_i$ for $j\ne i$ lies in $J_i$.
The map
\[
 \pi:E=\End_Q(A)\longrightarrow \prod_i\Mat_{m_i}(D_i)
\]
that keeps the equal-type diagonal blocks modulo $J_i$ is a
surjective ring homomorphism. An element of $E$ is invertible if
and only if its image is invertible. The kernel $J$ is nilpotent.
\end{lemma}

\begin{proof}
For any endomorphism $h$ of a finite module, once powers have
stabilized the image and kernel, the restriction of $h$ to its
stable image is bijective. Thus the image and kernel of a large
power intersect trivially and sum to the module by counting.
On an indecomposable module this implies that each nonunit is
nilpotent. Composing a nonunit with an endomorphism on either side
cannot yield a unit, by finiteness. If two nonunits summed to a
unit, multiplying by its inverse would give a nonunit $a$ with
$1-a$ also a nonunit. The finite geometric series for nilpotent
$a$ contradicts this. This proves the assertion about $J_i$.
An invertible composite through $M_j$ would make $M_i$ a direct
summand of $M_j$, contrary to the choice of types. This also proves
multiplicativity of $\pi$. Its surjectivity follows by lifting entries.

Every $1-z$ with $z\in J$ is invertible. Eliminate one individual
indecomposable copy at a time. Its diagonal pivot is a unit since
it is $1$ modulo the corresponding $J_i$. In the Schur complement
the corrections between copies of one type are nonunits, either
because they factor through a different type or because they
include a map in $J_i$. Thus the smaller matrix again has identity
image. Induction proves invertibility. For any element with
invertible image, lift an inverse of the image and apply this fact
to the product. This gives the stated unit criterion.

Finally take $l$ such that $J^l=J^{l+1}$, possible by finiteness.
A nonzero finite left $E$-module $L$ with $L=JL$ would have a
minimal generating list $v_1,\ldots,v_a$ with
$v_1=\sum_h z_h v_h$, $z_h\in J$. The unit $1-z_1$ eliminates $v_1$,
a contradiction. Apply this to $L=J^l$. In particular at most
$1+\log |E|$ powers are needed to reach zero.
\end{proof}

For completeness, given two indecomposable decompositions, project
one summand $M$ through all the summands of the other decomposition
and back to $M$. These composites sum to its identity. At least
one is a unit by the local property just proved. The projection
from $M$ to that summand is therefore an isomorphism by
indecomposability. Replacing the summand by $M$ still gives a
direct sum, since this projection is an isomorphism. Passing to the
quotient by $M$ proves the claimed uniqueness by induction.

\subsection{Removing the dependence on a chosen class}

The sets $U_i=U_i(b)$ determine subgroups
\begin{equation}\label{eq:W}
 W_i=J_i U_i+\sum_{j\ne i}\Hom_Q(M_j,M_i)_*U_j,\qquad
                         L_i=U_i/W_i .
\end{equation}
Here products of sets of maps and subgroups denote additive spans.
Composition shows that $W_i$ is $E_i$-stable. Thus $L_i$ is a left
vector space over $D_i$. The images of the $m_i$ components of
type $i$ span it by \eqref{eq:rows}. The point of taking this
quotient is that a row may be corrected by an arbitrary element of
$W_i$ without affecting invertibility of the resulting matrix.

\begin{lemma}[Row correction]\label{lem:correction}
For $z\in J$ the possible vectors $z_*b$ form exactly
$\bigoplus_i W_i^{m_i}$. If for each $i$ one chooses $m_i$
elements of $U_i$ whose images span $L_i$, the resulting vector
$b'$ is a translate of $b$ by an element of $\Aut_Q(A)$.
\end{lemma}

\begin{proof}
The possible entries of a row of $z$ have no restrictions on
off-type columns and belong to $J_i$ on columns of the same type.
Consequently the row values lie in $W_i$. Conversely each term
in \eqref{eq:W} is obtained by composing an arbitrary row from
$A$ to one of the $M_j$ with the indicated map to $M_i$.
The entries from copies of $M_i$ are in $J_i$ by
Lemma~\ref{lem:local}. We may sum such rows and choose them
independently in every output position.

Two ordered spanning lists of length $m_i$ in $L_i$ are related
by invertible row operations over $D_i$. This follows by reducing
each list to the same basis followed by zeros. Lift the resulting
matrices entrywise to a block diagonal element $u$ of $E$. The
difference $b'-u_*b$ belongs to $\bigoplus_i W_i^{m_i}$. Choose
$z\in J$ correcting it. Then $u+z$ takes $b$ to $b'$ and is
invertible since its image under $\pi$ is invertible.
\end{proof}

\begin{corollary}\label{cor:complete}
On an ordered model of $A$ over an ordered $Q$, the sets $U_i$
determine the $\Aut_Q(A)$-orbit of $b$. If $d_+(M_i)\le r$ for
all $i$, one can construct a canonical member of that orbit and
a witnessing automorphism in polynomial time for fixed $r$.
\end{corollary}

\begin{proof}
An automorphism of $A$ merely permutes the available rows in
\eqref{eq:images}. In the reverse direction, if $b$ and $b'$
give the same sets then the components of $b'$ span the same
$L_i$ and the lemma applies.

Use fixed ordered cocycle coordinates and reduce modulo boundaries
as in Section~\ref{sec:setup}. Enumerate the elements of each $U_i$
once, sorted by the resulting representatives. Traverse this list,
keeping the first element outside the span of the preceding selections
modulo $W_i$, until a basis of $L_i$ is obtained. Append zeroes to
reach length $m_i$. This is the prescribed list for $b'$.
All necessary maps between indecomposables can be listed by the
additive rank bound. All spans can be obtained by taking additive
spans after applying the listed scalars. Equivalently one may
work directly within the polynomial-size lists $U_i$. Recover the
row operations by elimination and the row corrections by solving
the additive congruences or keeping preimages of span generators.
The final cocycle representatives are chosen on the ordered models.
Sorting a particular input list of generators of $U_i$ alone would
not have given this invariance.
\end{proof}

\begin{example}
Suppose $A=C_p^a\oplus C_{p^2}^b$ is central with $a,b>0$. Write
$U_1,U_2$ for the two image groups, $\iota:C_p\to C_{p^2}$ for
multiplication by $p$ on representatives, and $\rho$ for reduction
in the other direction. Then $W_1=\rho_*U_2$ and
$W_2=pU_2+\iota_*U_1$. The two choices of basis are coupled by
these cross terms. No injectivity of $\iota_*$ on second cohomology
is needed. This illustrates why the actual images of coefficient
maps appear in \eqref{eq:W}.
\end{example}

\section{Lifting a specified quotient isomorphism}\label{sec:fixed}

The next result separates the recovery of actual group maps from
the still unresolved task, at this stage of the proof, of choosing
an ordering of the quotient.

\begin{proposition}\label{prop:fixed}
Given abelian normal subgroups $A_i\triangleleft G_i$ by lists and
a specified isomorphism $G_1/A_1\to G_2/A_2$, one can compute in
polynomial time the coset of isomorphisms of $G_1$ to $G_2$ carrying
$A_1$ to $A_2$ and inducing the specified map. There are no
restrictions on the actions or the minimum numbers of generators.
\end{proposition}

\begin{proof}
Identify the quotients with $Q$ by the supplied isomorphism. Let $m$
be the least common multiple of the exponents of the kernels and
put $D=\ZZ/m\ZZ$. If both kernels are trivial, the prescribed map
is already the answer. In all other cases form additive groups
of triples from object $i$ to object $j$ given by
\[
 L_{ji}=\{(u,s,t): u\in\Hom_Q(A_i,A_j),\ s\in D,\
   t:Q\to A_j,\ t(1)=0,\ u f_i-s f_j=\delta t\}.
\]
The rightmost triple acts first in the following bilinear
composition:
\[
         (v,a,w)(u,s,t)=(vu,as,vt+s w).
\]
Applying $v$ to the first defining equation and adding $s$ times
the second proves closure. In a triple product with further left
factor $(h,b,z)$ the third entry is $hvt+s hw+as z$ for either
bracketing. The identity in each diagonal group is $(1,1,0)$.
Thus two-by-two matrices with these entries and the indicated
source and target indices form an associative unital finite ring
$B$. Write $e_1,e_2$ for its two diagonal identity idempotents.

An invertible arrow between the two objects has both its map $u$
and its scalar $s$ invertible, by the first two entries of the
inverse identities. Conversely, if these entries are invertible
then the inverse arrow is
\[
        (u^{-1},s^{-1},-s^{-1}u^{-1}t).
\]
Membership follows by applying $-s^{-1}u^{-1}$ to the original
cocycle equation. Multiplying all three entries of an invertible
arrow by $s^{-1}$ gives a scalar-one arrow. This normalization
respects composition, and scalar-one isomorphisms correspond
exactly to the desired lifts by \eqref{eq:lift}.

To find an invertible arrow use the two right $B$-modules $e_1B$
and $e_2B$. A right module map $e_iB\to e_jB$ is left multiplication
by the image of $e_i$, which belongs to $e_jBe_i=L_{ji}$. The
inverse identities of module maps are precisely the two arrow
inverse identities. Use the deterministic constructive module
isomorphism algorithm of \cite[Corollary~1.2]{CT}, over the opposite
ring for left-module conventions. This gives a witness or detects
failure. On success, generators of $(e_1Be_1)^\times$, with
identity $e_1$, normalize to generators for the automorphisms
above the identity of $Q$. Indeed all those automorphisms are
already represented by scalar-one units. We compute the generators
using \cite[Theorem~1.6]{Sk}.

For the complexity check, describe each $u$ by the images of the
additive generators of $A_i$. Add the order relations on the images,
the equivariance equations for the elements of $Q$, and the displayed
cocycle equation in cyclic coordinates. The $L_{ji}$ are kernels
of systems of polynomial size. The matrix multiplication table
on additive generators is obtained by the bilinear formula.
The module action tables are restrictions of that multiplication.
The additive orders of all rings and modules have polynomial
bit length. Their prime divisors divide $m$ and hence are at most
$\max_i |G_i|$. The unit algorithm costs polynomial time in the
presentation size and the largest prime divisor of the ring order.
These are exactly the parameters needed here. At no point is it
necessary to divide by a scalar of a noninvertible arrow.
\end{proof}

\begin{remark}
This argument addresses the generator restriction discussed after
Corollary~1.5 in \cite{Sk} and the nonunit scalar issue raised in
\cite[Section~8]{GQ}. The prime bound comes from the table model.
The argument gives no unrestricted bit-polynomial unit group
algorithm for a general compact ring. The use of the two idempotents
retains the scalar as part of the isomorphism problem throughout.
\end{remark}

\subsection{An elementary alternative for bounded summands}

For the first two theorems of this paper the ring algorithms in
Proposition~\ref{prop:fixed} can be dispensed with. We record this
alternative both to identify the dependencies of the central case
and to verify the automorphism part of the output.

Assume the kernels are given as sums of modules of bounded additive
rank per indecomposable summand. Section~\ref{sec:rank} explains
how to find these sums. With a quotient identification fixed,
enumeration of the additive isomorphisms between two individual
summands tests whether they are isomorphic as modules. Pair equal
types. If this succeeds, identify the kernels. Equality of the
$U_i$ decides existence and gives a map $u$ by
Corollary~\ref{cor:complete}. Solving \eqref{eq:lift} gives $t$.

For generators it remains to compute
\[
           H=\{u\in E^\times:u_*b=b\}.
\]
Modulo $J$, the image $\pi(H)$ is exactly the product over $i$
of the stabilizers of the ordered lists of components of $b$
in $L_i$. Necessity follows by reduction. For sufficiency lift any
such matrix and apply Lemma~\ref{lem:correction}. In a basis
reducing the list to a basis followed by zeros, the stabilizer
consists of the matrices
\[
                \begin{pmatrix}1&B\\0&D\end{pmatrix},
                    \qquad D\text{ invertible}.
\]
Indeed the first columns must equal the corresponding columns of
the identity. Elementary row additions, swaps and nonzero row
scalings generate the lower diagonal group by elimination. The
upper unipotent group is generated by single-entry additions.
All scalars may be listed since $|D_i|\le |E_i|\le n^r$.
Conjugate back and lift these generators by row correction.

Put $I=\{z\in J:z_*b=0\}$. This is an additive subgroup closed under
multiplication, with $I^l=0$ whenever $J^l=0$. The kernel of
$\pi$ on $H$ is $1+I$. For $h\ge1$ the map
\[
       1+I^h\longrightarrow I^h/I^{h+1},\qquad
                       1+x\longmapsto x+I^{h+1}
\]
is an additive quotient homomorphism with kernel $1+I^{h+1}$.
Here the group operation on the domain is multiplication. The
claim follows from $I^{2h}\subseteq I^{h+1}$ and the finite
geometric inverse. Compute $I$ by additive congruences with
coboundary variables. Generate $I^{h+1}$ additively by pairwise
products of additive generators of $I^h$ and $I$, reducing the lists
after each step. The power bound in Lemma~\ref{lem:local} and
$\log |E|\le (\log |A|)^2$ give polynomial cost for nontrivial
$A$. Taking $1+x$ for the additive generators at every stage
generates the kernel by descending induction.

Lift the resulting generators of $H$ to automorphisms of the
extension by solving for $t$. Finally include additive generators
of the solutions of $\delta t=0$ with $u=1$. They generate all
remaining choices over the identity map of both $Q$ and $A$,
by \eqref{eq:lift}. This proves the required elementary alternative.

\section{The moving quotient and its small ground set}\label{sec:quot}

\subsection{Finding simple coordinates}

If $Q=1$ the group is abelian. The ordered elementary divisor
model is a canonical table and a witnessing labeling comes from
Smith form. The preceding results also give the automorphism
generators. We assume $Q\ne1$ henceforth.

Since $Q$ has trivial radical, its socle is a direct product of
nonabelian simple groups. We recall why these groups and their
individual positions can be recovered. Distinct minimal normal
subgroups have trivial intersection and commute. Each is
characteristically simple, as any characteristic subgroup of it
would be normal in $Q$. A finite nonabelian characteristically
simple group is a direct product of isomorphic nonabelian simple
groups. Indeed the images of one minimal normal subgroup under
automorphisms generate the whole group. Distinct images commute,
and their centers are trivial since the center of the whole group
is characteristic and proper. Their product is therefore direct.
In that product each factor has to be simple by minimal normality.
An abelian minimal normal subgroup of $Q$ would be solvable,
which excludes the remaining case.

A minimal normal subgroup of a table group is the normal closure
of any of its nonidentity elements. Find all by taking the minimal
nontrivial subgroups among these closures. Apply this first in $Q$
and then inside the resulting socle $S$ to recover its individual
simple factors, including their positions in a repeated product.
Write
\[
      S=\prod_{i\in V}T_i,\qquad k=|V|,\qquad Y=Q/S.
\]
Here $k\le\log_{60}n$ since every nonabelian finite simple group
has order at least $60$. The centralizer $C_Q(S)$ is normal. If it
were nontrivial it would contain a minimal normal subgroup of $Q$
and hence meet $S$ nontrivially, contradicting $Z(S)=1$.

Conjugation thus realizes $Q$ faithfully inside $\Aut(S)$, with
$S$ identified with $\Inn(S)$. Under the map
$\Aut(S)\to\Out(S)$ the group $Q$ is the full preimage of its
image $Y$, since it contains the kernel. Every isomorphism of
two such quotients restricts to an isomorphism of their socles,
and under these faithful representations it acts by conjugation
by that restriction. Conversely an isomorphism of the socles
transporting the two subgroups $Y$ gives a quotient isomorphism by
conjugation. No independent isomorphism search over $Y$ is needed.

Use the two-generation theorem for nonabelian finite simple groups
\cite{Burness,BCGQ} to construct a fixed model for each factor
type. Enumerate all ordered generating pairs, number the elements by
the first positive words that reach them in increasing length and
lexicographic order, including the empty word, and take the least
table. Breadth-first search performs each trial in polynomial time.
An isomorphism carries the set of generating pairs to its counterpart
and preserves equality of words. The selected table consequently
depends only on the type. A fixed generating pair of the model
also permits enumeration of every isomorphism to the model by
trying its possible inverse images and checking all products.

Every isomorphism of the socles permutes isomorphic simple factors
and acts by an internal identification on each. We use \emph{all}
choices of identifications with the fixed models. The number
of trials on one input is bounded by
\begin{equation}\label{eq:internal}
           \prod_{i\in V} |T_i|^2=|S|^2\le n^2 .
\end{equation}
In one trial the remaining coordinate changes are pure permutations
of the positions preserving the model types. When two groups are
isomorphic, the restriction of an isomorphism pairs up the trials
on either side by transport of the identifications.

\subsection{Representing the action}

For a model $T$ use the ordered tables of $\Aut(T)$ and
$K_T=\Out(T)$, obtained by sorting the automorphisms as permutations
and ordering the cosets of $\Inn(T)$ by first representatives.
An element in $\Aut(S)$ is a permutation of the positions together
with a local automorphism attached to each source position. Its
outer image is described by replacing these automorphisms by their
classes in $K_T$. We compose the rightmost map first. In particular,
if $g$ has permutation $\tau$ and labels $g_i$ and $v$ has
permutation $\nu$ and labels $v_i$, the label of $gv$ at $i$ is
$g_{\nu(i)}v_i$. The same rule holds in the outer group.

We call the set
\[
                      \{(i,\tau(i),g_i):i\in V\}
\]
the coordinate word of $g$. Type tags distinguish local groups
and the full and outer conventions. Elements of $S$ can also be
recorded as tuples indexed by the positions, encoded as sets
of pairs with a position and a fixed model element. For each
$y\in Y$, taking the first representative in each local outer
coset gives $q(y)\in Q$. Choose the identity as representative of
the trivial coset, so $q(1)=1$. This section commutes with every
pure permutation carrying one quotient to another. It need not
preserve multiplication.

\subsection{The canonization result used here}

Our objects have atoms $V$ and are built recursively by forming
finite unordered sets and ordered tuples. Fixed tags and integers
can be represented by binary strings using the empty set and
its singleton as bits, with distinct tuple conventions for each
type of record. They require no additional movable atoms. In
particular every model table is fixed data. For a bijection of the
atoms we act on all occurrences simultaneously. We refer to this
action as transport. A construction is equivariant if constructing
after transport gives exactly the transport of the constructed
object. This includes the case of an unordered family of choices
that are individually noncanonical.

We use the following consequence of Schweitzer and Wiebking
\cite[Theorem~17 and Corollary~18]{SW}.

\begin{theorem}[Object canonization]\label{thm:sw}
For a nested object $X$ as above, one can compute a canonical
labeling coset on the $k$ atoms in time $2^{O(k)}L^{O(1)}$,
where $L$ bounds the size of the description by distinct
subobjects with their child lists. The coset gives a labeling
and generators of the automorphism group. The labeled image is
independent of the member of the coset chosen, and isomorphic
inputs have identical labeled images.
\end{theorem}

Here are representation details relevant to the size parameter.
One can identify equal subobjects by height, comparing ordered
child lists for tuples and sorted distinct child names for sets.
The proof of Theorem~17 in \cite{SW} stores a canonical labeling
at each member of the transitive closure for a fixed ambient
labeling coset. The ambient coset in those recursive calls remains
the same. Thus the shared description suffices. Equivalently,
invoke the set and tuple steps of that proof once per distinct
subobject, in increasing height. If comparisons of labeled children
are required, memoize the comparison of pairs of subobjects of
the two labeled descriptions. This evaluates recursive comparisons
in polynomial time in the two description sizes, including tuple
lengths. All children and their incidences are charged explicitly
in $L$. We only need the ambient group $\Sym(V)$, with model
types included in the object.

\paragraph{Keeping child types distinct.}
For precision we describe how we implement the unordered-set
step of this theorem. A child's canonical labeling coset \emph{alone}
need not determine its isomorphism type. Different children may
even have identical labeling cosets while their labeled images
are different. To preclude any ambiguity we group the children
\emph{before} replacing them by their cosets. Work with the full
ambient labeling coset throughout the recursion. For every child
$U$ let $\Lambda_U$ be its computed canonical labeling coset and
let $\widehat U$ be the labeled object obtained with a member of
$\Lambda_U$. Partition the children by equality of $\widehat U$,
ordering the classes by the labeled serializations described below.
The classes are transported in this order under isomorphisms.

Inside one class use the set of $\Lambda_U$ and apply the
$\mathrm{CLSet}$ construction of \cite[Lemma~15]{SW} to that set.
Distinct children here have distinct cosets. In fact, a labeling
belonging to both cosets would take both children to the same
labeled object and hence the children would be equal. Moreover,
a permutation carrying one of the cosets to another within this
class carries the corresponding children to each other. To see
this, transport the first child by the permutation and use a
labeling of the second child belonging to the transported coset.
The labeled images agree. The converse follows from equivariance
of the child labeling function. Consequently the set of cosets
has exactly the same stabilizer as the corresponding class of
children. The set labeling returned for this class is thus a
canonical labeling of the class itself.

Finally apply the ordered-tuple version of $\mathrm{CLInt}$
from \cite[Lemma~8]{SW} to the ordered list of class labeling
cosets. The stabilizer of this tuple is the intersection of the
stabilizers of all the classes, which is exactly the stabilizer of
the original set. Equivariance gives the other canonical labeling
axiom. For an ordered tuple of children, apply the ordered-tuple
procedure directly to their labeling cosets, retaining all
positions. Empty sets and tuples have the full ambient labeling
coset. This implements object replacement without ever collapsing
equal cosets across different child types. It introduces at most
one set invocation per nonempty class per distinct subobject and
one tuple invocation per distinct subobject. The number of these
invocations is polynomial in $L$.

For a labeled object we will need an ordinary string on which to
take a minimum over \eqref{eq:internal}. Process distinct subobjects
in increasing height, ordering their descriptions within each height
by tag and child-name list and assigning successive integer names.
For atoms use the labels. Sort and deduplicate set children before
assigning names. Include the full list of descriptions and the
root name in the string, with length prefixes. Identical labeled
objects yield the same serialization. Equality of strings implies
equality of the labeled objects by decoding in the indicated order.
No arbitrary naming from a storage implementation is used in this
comparison.

\section{Faithful restrictions of the coefficient classes}\label{sec:sylow}

Fix one indecomposable coefficient module $C$. It is a $p$-group
for some $p$, since primary parts are invariant summands. For now
the action may be arbitrary. Write $Q_P$ for the full preimage of
a Sylow $p$-subgroup $P$ of $Y$ under $Q\to Y$.

\begin{lemma}\label{lem:transfer}
Restriction $H^2(Q,C)\to H^2(Q_P,C)$ is injective.
\end{lemma}
\begin{proof}
This is the restriction and transfer identity \cite[Chapter~III]{Brown}.
We give the calculation to specify the action conventions. Put
$H=Q_P$. Suppose the extension given by $f$ splits on $H$, with
a homomorphic section $s$. Choose representatives $t$ of the
right cosets $Ht$ and write $t x=h(t,x)t_x$. With the chosen lifts
$\widehat x$ defining $f$, set
\[
 \widehat t\,\widehat x=a(t,x)s(h(t,x))\widehat{t_x},\qquad a(t,x)\in C.
\]
Expanding $\widehat t\,\widehat x\,\widehat y$ in two ways gives
\[
 a(t,x)+h(t,x)a(t_x,y)-a(t,xy)=t f(x,y).
\]
Apply $t^{-1}$ and sum over $t$. The identity
$t^{-1}h(t,x)=x t_x^{-1}$ and the permutation $t\mapsto t_x$
give
\[
        \delta\bigg(x\mapsto\sum_t t^{-1}a(t,x)\bigg)
                         =[Q:H]f.
\]
The index is prime to $p$, while $H^2(Q,C)$ is killed by the
exponent of $C$. Thus $[f]=0$, proving injectivity.
\end{proof}

To find a Sylow subgroup in the table $Y$, start with the trivial
$p$-subgroup $D$. Scan $N_Y(D)/D$ for an element of order $p$ and
adjoin a lift. This enlarges $D$ by a factor $p$. If $D$ is proper
in a Sylow subgroup, the normalizer condition in finite $p$-groups
and Cauchy's theorem guarantee success. At termination take all
conjugates, removing repetitions. There are at most $|Y|$.
For $p\nmid |Y|$ the single subgroup is trivial.

For every global class $b$ retain one set of pairs
\begin{equation}\label{eq:restriction}
 \left\{\big(P,\ \mathcal R(Q_P,C,b|_{Q_P})\big):
                          P\in\mathrm{Syl}_p(Y)\right\}.
\end{equation}
The subgroup is itself named by its set of outer coordinate words.
The object $\mathcal R$ will encode the restricted class under
position permutations fixing the ordered coefficient model.
Equality for one matching pair in \eqref{eq:restriction} implies
equality of the transported global classes by Lemma~\ref{lem:transfer}.
Conversely a comparison of global classes matches every restriction.
We form this set separately \emph{for each class} before collecting
the sets for all coefficient images. There is no need to make a
distinguished choice of Sylow subgroup.

\section{Equivariant generators of outer \texorpdfstring{$p$}{p}-subgroups}
\label{sec:generators}

The difficulty in encoding a restricted extension is the possible
number of different lifts of the same element. For example, choosing
one arbitrary lift of each member of a minimal generating set of a
$p$-group could involve $|C|^{\log_p |P|}$ trials. We will normalize
lifts by powers. To keep the number of normalized choices small,
we need control of the orders of the generators simultaneously.

\begin{theorem}\label{thm:gen}
Let $P\le Y$ be a $p$-subgroup in the coordinates of
Section~\ref{sec:quot}. There is a polynomial-time construction of a
nonempty polynomial-size family of generating sets $X$ of $P$
equivariant under all pure permutations carrying $P$ to another such
subgroup. Each member comes with a descending chain
\[
        P=H_1\ge H_2\ge\cdots\ge H_{a+1}=1
\]
and with rounds $X_\nu\subseteq H_\nu$ whose union is $X$. A round
has an integer priority $j_\nu\ge1$. Each $H_\nu$ has exponent
dividing $p^{j_\nu}$, and
\begin{equation}\label{eq:budget}
            \sum_{\nu=1}^a |X_\nu|j_\nu\log p=O(\log n).
\end{equation}
In particular $\prod_{x\in X}\ord(x)\le n^{O(1)}$. The constants
are uniform in the coefficient prime, the simple types and the
orbit lengths.
\end{theorem}

The empty generating set covers $P=1$. We prove the statement in
four steps. The first step organizes a possibly large permutation
orbit. The second builds a chain with elementary abelian quotients.
The third selects actual elements in those quotients without a
choice of ordering of the positions. The fourth bounds their orders.

\subsection{Compatible trees on one orbit}

Let $I$ be an orbit of the permutation image of $P$ and put
$d=|I|=p^b$. All its positions have the same model type. Use a
regular rooted tree with leaves $I$, height $b$, and $p$ children
at each internal node. A node can be specified by its descendant
leaf set. At each internal node give its children labels in
$\FF_p$, each used once. Require $P$ to act on the tree and to
carry the children of any node to those of its image by a
translation of their labels. Labelings are part of a trial, so the
translation attached to an element and a node is well defined
even if the element moves that node.

Such a tree exists. On a model tree the permutations acting by
child translations have order
\[
                   p^{1+p+\cdots+p^{b-1}}=p^{(d-1)/(p-1)}.
\]
Indeed one independently specifies a translation at every internal
source node and this determines a unique permutation. The exponent
equals $\sum_{h\ge1}\lfloor d/p^h\rfloor=v_p(d!)$. Thus this is
a Sylow subgroup of $\Sym(I)$. Conjugating the permutation image of
$P$ into it gives a compatible tree.

We now list all possibilities without enumerating $\Sym(I)$. At
a node with $u=p^h$ leaves, its setwise stabilizer $D$ in $P$ is
transitive on them. This holds at the root and persists for a child
that is a block of its parent stabilizer. Indeed an element taking
one of its leaves to another must preserve the block. The partition
into children is a $D$-invariant partition into $p$ blocks. After
fixing one leaf $w$ for enumeration, such partitions correspond to
subgroups of $D$ of index $p$ containing $D_w$. They are normal,
as any index-$p$ subgroup of a finite $p$-group is normal.
Consequently they are kernels of nonzero homomorphisms
$D\to\FF_p$ killing $D_w$.

The space of these homomorphisms, including zero, has cardinality
at most $u$. Indeed all factor through
$D/([D,D]D^p\langle D_w^D\rangle)$, an elementary abelian quotient
of order at most $[D:D_w]=u$. Its dual has the same cardinality.
Computing the homomorphisms is linear algebra over $\FF_p$ using
a variable for each element of $D$ and the multiplication relations.
For each partition the action induced on its children is cyclic
regular of order $p$. An admissible labeling is determined by the
child labeled zero and an isomorphism from this cyclic action to
the translations of $\FF_p$. There are at most $p(p-1)$ choices.

Recurse on all children using their stabilizers. At the end discard
trials that fail the compatibility requirement for elements moving
between nodes, checking the entire group $P$. Every compatible tree
occurs because the choices at each node exhaust the compatible
labelings there. The arbitrary leaf $w$ was used only to enumerate
the full partition set.

At height $h$ measured from the leaves there are $d/p^h$ nodes.
An upper bound for the number of complete local trials, even when
cross-node compatibility is ignored, is
\[
               \prod_{h=1}^b \left(p^h p(p-1)\right)^{d/p^h}.
\]
The same bound times the number of nodes controls intermediate
enumeration by a search processing one node at a time. Its binary
logarithm, apart from the last polynomial factor, is at most
\[
           d\log p\sum_{h\ge1}\frac{h+2}{p^h}=O(d).
\]
The constant is uniform since $\sum h/p^h=p/(p-1)^2$.
A singleton orbit contributes one trivial tree. Over all orbits
the number of trials is at most $2^{O(k)}$, polynomial in $n$.

\subsection{The chain}

Fix one choice of compatible trees. Put
$\alpha_T=v_p(|K_T|)$ for each model type $T$.
Use the outer automorphism bound
\begin{equation}\label{eq:kohl}
                       |K_T|=O(\log |T|)
\end{equation}
of Kohl \cite[Theorem~1]{Kohl}. We only need this order estimate.
Assign priority $h+\alpha_T$ to the nodes of height $h\ge1$ on
orbits of type $T$, and priority $\alpha_T$ to the local labels of
type $T$. Process priorities in decreasing order. Resolve ties
between types and tasks by the fixed order of the models and tasks.
Process \emph{all} nodes of a given type and height simultaneously.

At each round we have a current subgroup $H$, initially $P$.
We give a homomorphism $H\to\FF_p^D$ for a set of coordinates $D$,
and replace $H$ by its kernel $H^+$. Discard vacuous rounds.

\paragraph{Tree round.}
When nodes of height $h$ are reached, every ancestor translation
of this type has vanished on $H$. Thus $H$ fixes these nodes
individually. The translation on the children of each such node
is an additive coordinate on $H$. Use all those coordinates.

\paragraph{Local round.}
When the local labels of a type are reached, every position of
this type is fixed by $H$. Let $B_i$ be the projection of $H$
to the local label group $K_T$ at position $i$. It is a $p$-group.
For each nontrivial $B_i$ choose a surjection
$\theta_i:B_i\to\FF_p$, using the same homomorphism on identical
ordered subgroups. Existence follows from the existence of an
index-$p$ normal subgroup. We may take the lexicographically first
nonzero solution of the homomorphism equations, in the fixed model
order, by successive feasibility tests. Use these projections
followed by $\theta_i$ simultaneously. Replace $H$ by the kernel
and repeat the local task at the same priority until the projections
for this type all vanish.

Each nontrivial local projection shrinks by a factor at least $p$
in its round, so a position participates in at most $\alpha_T$
local rounds. If $\alpha_T=0$ there are no such rounds. At the end
the permutation and all local labels are trivial, and hence $H=1$.
The total number of coordinate occurrences is at most
\begin{equation}\label{eq:digits}
         \sum_I\frac{|I|-1}{p-1}+\sum_{i\in V}\alpha_{T_i}
                                  =O(\log n).
\end{equation}
For the last bound use \eqref{eq:kohl} and
$\sum_i\log |T_i|=\log |S|$. The chain depends on the trees
and fixed model conventions, and is independent of the choices
in the next step.

\subsection{Selecting representatives equivariantly}

In a round with coordinate map $c:H\to\FF_p^D$, take any subset
$D'\subseteq D$ on which projection identifies the image
isomorphically with $\FF_p^{D'}$. Such a subset exists by matrix
rank. Try every such subset in every round. Equation~\eqref{eq:digits}
bounds the number of joint choices by $2^{O(\log n)}$. A selection
of independent coordinates specifies a basis of a quotient, and
we still need a way of specifying lifts in the group.

For each selected coordinate extend its value to a function
$d:P\to\FF_p$. For a tree coordinate this is the child translation
from the node to its image under $g\in P$. For a local coordinate at
$i$, take the source label of $g$ at $i$, even if $g$ moves this
position, and decompose it as $a u$ with $u\in B_i$ and $a$ a
fixed representative of its coset $aB_i$. Choose identity for
the coset $B_i$ and otherwise use the model order. Put
$d(g)=\theta_i(u)$. These definitions have the common property
\begin{equation}\label{eq:digitadd}
             d(gv)=d(g)+c_d(v)\qquad(g\in P,\ v\in H),
\end{equation}
where $c_d$ is the coordinate of the round. For a node this follows
because $v$ fixes it, so the two translations add. For a local
coordinate, $v$ fixes $i$ and the local label is multiplied on
the right by an element of $B_i$. The coset representative remains
unchanged. In particular all these functions have value zero at
the identity.

The joint values from earlier rounds are constant on any $gH$.
Inductively they distinguish exactly those cosets. At the next
round \eqref{eq:digitadd} shows that each vector of selected values
occurs on exactly one coset $gvH^+$ inside $gH$. This proves by
induction that taking all selected values is a bijection of sets
from $P$ onto a product of copies of $\FF_p$.

For each selected coordinate choose the unique element having
value one there and zero at all other selected coordinates.
These elements can be found by a scan of $P$. Those selected for
a round lie in its $H$, since earlier coordinates vanish, and
span $H/H^+$ by their current coordinates. Induction starting at
the last round proves that their union generates $P$.

All choices distinguishing positions were included as full
families. All unenumerated choices in this construction are on
fixed model tables. A pure permutation of the positions carrying
$P$ to another subgroup therefore transports the whole resulting
family, including its round structure.

\subsection{The order bound}

At the start of a round of priority $j$, each element of the
current $H$ has order dividing $p^j$. To prove this, consider one
orbit of type $T$. If $\alpha_T>j$ then all tree and local actions
on it have already vanished. Otherwise put $l=j-\alpha_T$.
The permutation action preserves each subtree of height $l$
individually when the tree has that height available. All ancestors
of those subtrees have already been dealt with. For a shorter
tree the entire orbit has size at most $p^l$. In either case
permutation cycles have $p$-power lengths at most $p^l$. Raising
to $p^l$ therefore leaves a tuple of local labels on this orbit.
The element being raised belongs to a $p$-group, so each of the
remaining labels has order dividing $p^{\alpha_T}$. This proves
the assertion simultaneously on all orbits.

Charge each selected element to the orbit containing its selected
coordinate. The contribution of an orbit of size $d$ and type $T$
to the left side of \eqref{eq:budget} is bounded by
\begin{align*}
 d\log p\left(\sum_{h\ge1}\frac{h+\alpha_T}{p^h}
                              +\alpha_T^2\right)
  &=d\log p\left(\frac{p}{(p-1)^2}
               +\frac{\alpha_T}{p-1}+\alpha_T^2\right)\\
  &=O(d\log |T|).
\end{align*}
Indeed $\alpha_T\log p\le\log |K_T|$ and
$\alpha_T^2\log p\le(\log |K_T|)^2=O(\log |T|)$ by
\eqref{eq:kohl}. The first term times $\log p$ is bounded
absolutely. Summing over the orbits proves \eqref{eq:budget}.
All table operations, including verification of every trial, are
polynomial by the bounds above. This completes the proof of
Theorem~\ref{thm:gen}.

\begin{remark}
A bound on the number of generators alone loses information. Even
if each of logarithmically many generators has order bounded by a
polynomial in $n$, its contribution to the logarithm of the joint
cost might be of order $\log n$. The priority schedule charges
large exponents to sparse levels of the tree. It also prevents
a generator selected late on a small orbit from having high order
coming from an unrelated larger orbit.
\end{remark}

\section{Encoding the restricted extensions}\label{sec:record}

We now construct $\mathcal R$ in \eqref{eq:restriction} for a
trivial $Q$-action on a cyclic coefficient group $C=C_{p^a}$.
Fix a class on $Q_P$ and form the extension
\[
                   1\to C\to E\to Q_P\to1
\]
from any representative via \eqref{eq:mult}. In our applications
$|E|=|C||Q_P|\le |A||Q|=n$. We regard $C$ as a labeled subgroup
and $Q_P$ as labeled by coordinate words. Elements in the fibers
of $E\to Q_P$ initially have no invariant names.

\subsection{Local sections on the product of simple groups}

For each position $i$ restrict the extension to $T_i$.
In its ordered simple model choose a fixed cocycle representing that
local class. For example reduce an arbitrary representing cocycle
modulo the boundary lattice on the ordered table. The arithmetic
here never compares the indices $i$ to each other. Both the simple
group and the coefficient group have fixed orders as labeled sets.
There is a unique normalized section $s_i:T_i\to E$ with this
cocycle. A correction by a one-cochain realizes the chosen
representative. Two corrections differ by a homomorphism
$T_i\to C$, necessarily trivial since $T_i$ is perfect.

The full preimages of any two different $T_i,T_j$ commute.
Their commutators lie in $C$, which is central. The commutator
with a fixed lift on one side therefore induces a homomorphism
from the other simple factor to $C$ and vanishes by perfectness.
It follows that
\begin{equation}\label{eq:section}
               s(t)=\prod_{i\in V}s_i(t_i),\qquad t\in S,
\end{equation}
is well defined without choosing an order on $V$. Any isomorphism
of extensions over a pure permutation fixing the elements of $C$
carries $s$ to the corresponding section by uniqueness and
commutation. This argument does not require the extensions over the
simple factors to split.

\subsection{Power normalization}

Choose a generating set $X$ from Theorem~\ref{thm:gen}. For
$x\in X$ put $m_x=\ord(x)$ and take the common representative
$q(x)$ of Section~\ref{sec:quot}. We have $q(x)^{m_x}\in S$.
A lift $v$ of $q(x)$ satisfies
\begin{equation}\label{eq:power}
            v^{m_x}=a(v)\,s(q(x)^{m_x}),\qquad a(v)\in C.
\end{equation}
Replacing $v$ by $c v$ changes $a(v)$ by $m_x c$.
Use the least attainable value in the fixed order of $C$, keeping
\emph{all} lifts attaining it. The set is nonempty and has size
\[
                   |C[m_x]|=\gcd(p^a,m_x)\le m_x .
\]
It is equivariant since every term of \eqref{eq:power} other than
the choice of lift is transported by the prescribed map. In
particular the exponent used here is the order in $P$. Using the
order of $q(x)$ in $Q_P$ could invalidate the estimate.

Try all the surviving choices jointly. The total number per
generating set is at most $\prod_{x\in X}m_x$, polynomial by
Theorem~\ref{thm:gen}. We never take a joint product over the
various coefficient classes or Sylow subgroups. Each family is
stored separately in the containing object.

\subsection{A dictionary without new atoms}

The following general device encodes a small group through a
named generating alphabet. It applies equally to noncentral
extensions. A name is itself an object on the original positions.
It must encode the intended quotient element, and in the case
of a kernel element it specifies that element exactly.

\begin{lemma}\label{lem:dictionary}
Let $E$ be a group of order $N$ and let $Z$ be a finite set of
names with values $g_z\in E$, generating $E$ and including a
distinguished identity symbol. There is an object built on the atoms
of the names, of size polynomial in $N$ and the total size of
the names, with the following property. A bijection of the atoms
transports the object to a second such object if and only if it
transports the name set and there exists a group isomorphism
carrying every value to the value of the corresponding name.
\end{lemma}

\begin{proof}
Set $D_0(e)$ equal to the bit indicating $e=1$ and recursively put
\begin{equation}\label{eq:dictionary}
            D_{j+1}(e)=
               \{(z,D_j(e g_z^{-1})):z\in Z\}.
\end{equation}
Starting at $D_j(e)$ and following the names of a word of length
$j$ in reverse order returns the true bit exactly when the word
has value $e$. A generating alphabet for a finite group generates
it as a monoid, since an inverse is a positive power or the
identity. A shortest path to any element has length at most $N-1$.
Pad by identity symbols to get length $N$. Thus the objects
$D(e)=D_N(e)$ are distinct as $e$ runs over $E$.

Take the ordered pair of sets
\[
 \left(\{(z,D(g_z)):z\in Z\},\
       \{(D(e),D(e'),D(ee')):e,e'\in E\}\right)
\]
together with $N$. If the object is transported, distinctness of
the names $D(e)$ forces a bijection on the group elements, and
the second set makes it multiplicative. The first set enforces
the stated correspondence of the $g_z$. Conversely the required
isomorphism transports the $D_j$ by induction on $j$, and thus
transports the object.

There are $N(N+1)$ pairs $(j,e)$ for which an object is formed.
Each step uses at most $|Z|$ references to the preceding level,
with the subobjects shared. Thus the recursion requires
$O(N^2(1+|Z|))$ entries in addition to the shared names. The table
and dictionary satisfy the same bound. No set of all words is
expanded.
\end{proof}

Apply the lemma using disjoint tags for the following names:
\begin{enumerate}
\item a fixed label for every $c\in C$, with value $c$,
\item a coordinate word for each $t\in S$, with value $s(t)$,
\item the full quotient word of each selected representative
$q(x)$, with value the chosen lift of $q(x)$,
\item the identity symbol.
\end{enumerate}
The symbols generate because their values contain $C$, project
onto $S$ in its preimage, and generate modulo that preimage.
Distinct names may have identical values. The construction uses
no extra atoms for $E$ even when its order is close to $n$.

\begin{proposition}\label{prop:restricted}
Take the set of dictionary objects over every generating set and
every allowed joint lift. The resulting object $\mathcal R$
has polynomial size. Under a pure permutation matching the quotient
and $P$, transport of $\mathcal R$ is equivalent to equality of
the transported restricted extension classes with $C$ fixed
pointwise.
\end{proposition}

\begin{proof}
The choice family is nonempty. If the two sets match, any record
and its mate give an extension isomorphism by
Lemma~\ref{lem:dictionary}. It fixes $C$ pointwise and acts on
$Q_P$ as prescribed, since it has the prescribed effect on $S$
and the $q(x)$, which together generate $Q_P$. Hence the classes
agree by \eqref{eq:lift}. Conversely equality of the transported
classes gives such an extension isomorphism. It preserves the
local sections, carries all generating choices to allowed choices
and preserves the values in \eqref{eq:power}. Applying the same
reasoning to the inverse proves equality of the sets. All lists
used in constructing a record are polynomial by the preceding
bounds.
\end{proof}

The proposition also shows independence of the chosen representing
cocycle on $Q_P$. A change by a boundary gives an extension
isomorphism acting identically on the quotient and the kernel.
This is useful because we have no preferred ordering of $Q_P$
until after canonization.

\section{Constructing a canonical group}\label{sec:central}

We assemble the preceding constructions into a proof of
Theorem~\ref{thm:main}. We distinguish the canonical object on a
small set of atoms from the much larger multiplication table
that it determines.

\subsection{The object in one choice of simple coordinates}

For a trial of \eqref{eq:internal}, form the following data on $V$.
\begin{enumerate}
\item Record the type of each position by its ordered model and
record $Q$ and $Y$ by their sets of coordinate words. Include the
ordered elementary divisor data of $A$ with multiplicities.
\item For each cyclic summand type $C$ make the set of records
\eqref{eq:restriction} for all distinct classes of $U_C([f])$ in
\eqref{eq:images}. Use the appropriate prime and identify $C$ with
its standard ordered model. Tag the set by the coefficient type.
\end{enumerate}
All tags are constants or objects over the same ground set $V$.
If $A=1$, the second part is empty. In that case the first part
alone describes a group with trivial solvable radical.

\begin{lemma}\label{lem:object}
A bijection of the position sets between two trials transports the
displayed object if and only if it is a type-preserving permutation
transporting the quotients and the induced quotient isomorphism
lifts to the two groups.
\end{lemma}

\begin{proof}
After transport of the first data we can identify the two quotients
and the abstract coefficient groups. Any lift carries the two
cohomology classes to one another up to a coefficient automorphism.
The sets $U_C$ therefore match, with each target $C$ fixed pointwise.
The restriction records match by Proposition~\ref{prop:restricted}.
In the other direction, transport of the second data gives equality
of each set of global classes by Proposition~\ref{prop:restricted}
and Lemma~\ref{lem:transfer}. Corollary~\ref{cor:complete} and
\eqref{eq:lift} imply existence of a lift.
\end{proof}

\subsection{Ordering the quotient}

Apply Theorem~\ref{thm:sw} to the object of each trial. For a
member of its canonical labeling coset, serialize the labeled object
as described in Section~\ref{sec:quot}. Choose the least serialization
across the trials. Isomorphic groups have the same set of
serializations, since an isomorphism pairs the internal choices and
transports the objects by Lemma~\ref{lem:object}. Thus any minimizing
trial with any of its canonical labelings gives the same labeled
object. The labelings themselves may differ.

Order the elements of $Q$ by their labeled coordinate words, sorting
source positions by their atom labels. Put the identity first.
The products are computed by the rule in Section~\ref{sec:quot}.
This gives the same ordered group $Q_0$ whenever the labeled objects
are equal, and supplies a map $\beta:Q\to Q_0$. Order $A$ by
the standard elementary divisor model $A_0$, and choose any
isomorphism $\eta:A\to A_0$. Transport the extension by
$\beta,\eta$, obtaining a cocycle $f_0$ over $Q_0$.

\subsection{Recovering a table from the object}

The chosen $f_0$ need not be canonical. Its coefficient image sets
in the ordered cohomology groups \emph{are} canonical. Indeed two
minimizing choices with identical labeled objects give a pure
permutation between the two coordinate trials by composing their
labelings. Lemma~\ref{lem:object} makes this a liftable quotient
map. Consequently the coefficient image sets agree over the
common ordered quotient. This applies across different input
tables as well as within one input.

Recompute $U_C([f_0])$ on the ordered tables. This avoids having
to invert the encoding of the Sylow restrictions. By
Corollary~\ref{cor:complete} choose the prescribed class $b_*$
from these sets. Let $f_*$ be its reduced normalized cochain
representative in the common ordered coordinates. The multiplication
table we output is
\[
          (a,x)(a',y)=(a+a'+f_*(x,y),xy)
                       \quad\text{on } A_0\times Q_0,
\]
numbered in a fixed lexicographic order. Every choice entering
this formula is now a function of the labeled object. To witness
the isomorphism, recover $u$ with $u_*[f_0]=b_*$ by row correction
and solve $u f_0-f_*=\delta t$. For an input element written with
the original section as $a\sigma(x)$ a witnessing labeling is
\[
                 a\sigma(x)\longmapsto
                     (u\eta(a)+t(\beta(x)),\beta(x)).
\]
Equation~\eqref{eq:lift} proves that it preserves multiplication.
This completes the construction of the canonical table. In
particular equal outputs imply isomorphic inputs without any
completeness assumption on a string comparison heuristic.

\subsection{All automorphisms}

For clarity we describe the full coset construction on two inputs.
It suffices to run it on two copies of the same input to compute
the automorphism group. Fix a target trial and enumerate the
source trials. Any isomorphism is realized by some such branch,
because the target model identifications can be pulled back on
the simple factors. In one branch, compare the labeled images from
Theorem~\ref{thm:sw}. For equal images, composing the labelings
gives a position bijection and the source labeling coset gives
generators of the object automorphism group. We thus obtain an
entire coset of position bijections.

The induced maps on $Q$ are obtained by direct transport of
coordinate words. By Lemma~\ref{lem:object}, all these maps lift.
Lift one representative between the two groups and each source
generator from the source to itself using Section~\ref{sec:fixed}.
Include generators of the kernel on the quotient, obtained by
lifting its identity. These generate every possible difference
from the chosen branch representative. Indeed an arbitrary
allowed quotient automorphism is a product of generator images,
and after removing the corresponding product of lifts only an
element of the kernel remains. No homomorphic choice of lifts
is needed.

If all branches are empty, the comparison fails. Otherwise let
$\phi_0$ be one successful group isomorphism. For every other
successful branch representative $\phi_i$ add $\phi_0^{-1}\phi_i$
to the accumulated source generators. Every difference from
$\phi_0$ is a product of one of these elements with a source
automorphism from its branch. Conversely all included generators
are actual automorphisms. This gives the full coset.

\subsection{Size check}

There are at most $n^2$ trials of local identifications. In each
trial the coefficient record involves at most $\log n$ types,
at most $|A|$ images per type and at most $|Y|$ Sylow subgroups
per image. For one Sylow subgroup there are
$2^{O(k)}2^{O(\log n)}$ tree and coordinate trials and at most
$n^{O(1)}$ joint lift choices in each. Each dictionary is built
from a table of order at most $n$ and an alphabet of polynomial
size. These factors are multiplied once, because the enclosing
operation is formation of a set of records. In particular the
number of types does not occur as a multiplier of the exponent
of $n$.

The object has polynomial description size and $k\le\log_{60}n$
atoms. Theorem~\ref{thm:sw} costs $2^{O(k)}n^{O(1)}=n^{O(1)}$
in each trial. All subsequent operations on a labeled image,
all group lifts and all combinations of generator lists are
polynomial. This proves Theorem~\ref{thm:main}.

\begin{remark}
The canonical table is not asserted to be lexicographically
least among all relabelings of the input. Choosing a minimum over
the small family of canonical object images is the only
minimization across the simple coordinates. The actual table is
synthesized from the ordered quotient and coefficient data.
\end{remark}

\section{Noncentral actions of bounded additive rank}\label{sec:rank}

We prove Theorem~\ref{thm:rank}. The coefficient images and the
canonization procedure still apply. Two difficulties arise. A
simple factor acting on the coefficients need not have a unique
section for a given local cocycle. Furthermore, the norm operator
for a lift of a generator can have a large kernel. We address them
in turn.

\subsection{Recognizing the module condition}

For the current module $A'$ in a direct decomposition, enumerate
all tuples of at most $r$ elements and take their additive spans.
Retain the nonzero invariant spans $M$ admitting a $Q$-equivariant
retraction from $A'$. Invariance is tested on the tables. To test
retraction, enumerate the additive maps $A'\to M$ and check
equivariance and restriction to $M$. The number of maps is at most
$|A'|^r$. Equivalently solve the linear congruences for these
conditions.

Take a successful span of minimum order. It is indecomposable,
since a nonzero proper direct summand would inherit a retraction
by composition and be generated by the projections of the same
tuple. Replace $A'$ by the kernel of the retraction and continue.
Each step at least halves the order. Failure on a nonzero remainder
disproves the condition by uniqueness of the indecomposable
multiset. Conversely completing the process proves the condition.
The procedure uses $n^{O_r(1)}$ time.

\subsection{Encoding the module and its coefficient images}

For a summand $M$, use the ordered model $C$ of its additive
group. Take the set of all action tables
\[
                          \rho:Q\to\Aut(C)
\]
arising under all additive identifications of $M$ with $C$.
Represent each table by a set of pairs consisting of a quotient
word and a fixed model automorphism. There are at most $|C|^r$
tables. Two summands of the same additive type give either equal
sets or disjoint sets of tables, according as they are isomorphic
or nonisomorphic as modules. Tag each distinct such set by the
multiplicity of the module type. Include the additive type itself.

For each table in a set, include with that individual table the
set of coefficient classes
\[
            U_{C,\rho}([f])=\{\lambda_*[f]:
                       \lambda\in\Hom_Q(A,C_\rho)\}.
\]
They are listed by the bounds in Section~\ref{sec:images}. The
records must match for the same quotient permutation that matches
the actions. After matching the module types, one may identify
the two full kernels by an arbitrary compatible module isomorphism.
The resulting equality of the $U_i$ is precisely the criterion of
Corollary~\ref{cor:complete}. Conversely an extension comparison
carries all tables and their coefficient sets to their partners.

We need only encode a class for a single fixed action table $\rho$,
with the coefficient group $C$ fixed pointwise. The transfer
calculation of Lemma~\ref{lem:transfer} applies. As before fix a
Sylow subgroup $P\le Y$ at the prime of $C$ and take the extension
$E$ of $Q_P$ by $C$ for the restricted class.

\subsection{The active factors}

Call a factor $T_i$ active if it acts nontrivially on $C$.
Write $S_1$ for the product of the active factors and $S_0$ for
the product of the remaining ones.

\begin{lemma}\label{lem:active}
At most $r^2$ factors are active.
\end{lemma}
\begin{proof}
The kernel of the map $\Aut(C)\to\GL(C/pC)$ is a $p$-group.
Indeed filter it by the subgroups acting trivially on $C/p^jC$
for $j\ge1$. The displacement $g-1$ of an element of the $j$th
subgroup gives a map into $p^jC/p^{j+1}C$. The displacement of
a product is the sum of the displacements modulo $p^{j+1}C$.
The kernel at this level is the next subgroup, proving the claim.
An active nonabelian simple group therefore acts faithfully on
$C/pC$ by simplicity and the impossibility of injecting it into
a $p$-group.

Now adjoin the images of the active factors one at a time and
consider their simultaneous centralizer in the full matrix algebra
on $C/pC$. Before a given factor is adjoined its image belongs to
the centralizer of the preceding images, by commutation. Since
its own image is nonabelian, some element of it fails to centralize
that image. Thus the dimension of the centralizer decreases
strictly at every step. The ambient dimension is at most $r^2$.
\end{proof}

Try every ordering of the active factors. In each active factor
take a fixed generating pair in the model and try every lift of
that pair to $E$. The joint cost is at most $|C|^{2r^2}$ times
the bounded number of orderings. For each model element take a
fixed word in the pair giving it, using the empty word for the
identity. Evaluating these words on the lifts yields a normalized
section over each active factor. Over the inactive factors use the
unique local sections of Section~\ref{sec:record}. Their preimages
centralize $C$ and commute with one another by the same argument
as before. Multiply the sections in the chosen active order and
then the inactive sections, obtaining $s:S\to E$. We make no
assumption about commutation of the active lifts. The full family
of these choices is equivariant under permutations matching the
action table. Within a trial the chosen active order also orders
$S_1$ by the model coordinates.

\subsection{A bound for kernels of norm operators}

For $x\in P$ and a representative $q_x\in Q_P$ of $x$ let
$m=\ord(x)$ and $U=\rho(q_x)$. For any lift $v$ of $q_x$ the
offset of $v^m$ is defined by \eqref{eq:power}, with $q_x$ in
place of $q(x)$. In this case replacing $v$ by $c v$ changes the
offset by
\[
                   N_m(U)c,\qquad
                   N_m(U)=1+U+\cdots+U^{m-1}.
\]
The identity follows by moving the factors $c$ successively to the
left, using conjugation by $v$. Normalizing to the least possible
offset leaves exactly $|\ker N_m(U)|$ choices.

\begin{lemma}\label{lem:norm}
Let $C$ be a finite abelian $p$-group with $d_+(C)\le r$ and let
$m=p^e$. Then $|\ker N_m(U)|\le m^r$ if either of the following
conditions holds.
\begin{enumerate}
\item $p>2r+1$ and $U$ acts on $C/pC$ with $p$-power order.
\item $U$ acts trivially on $C/p^2C$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $C$ as a quotient of $\ZZ^l$, $l=d_+(C)$, with the diagonal
relations of the cyclic decomposition. Lift the images of the
generators to an integral matrix $M$. In the first case $M$ modulo
$p$ is unipotent, so $(M-1)^r$ vanishes modulo $p$. In the second
case we may choose $M\equiv1\bmod p^2$, since the displacement of
each generator has a lift in $p^2\ZZ^l$. This works also in the
coordinates of exponent $p$.

For $B=M^{p^i}$ the respective properties persist. Put $D=B-1$.
The integral identity
\[
 N_p(B)=p\,1+\sum_{t=1}^{p-2}\binom p{t+1}D^t+D^{p-1}
\]
shows that the last term vanishes modulo $p^2$ in both cases.
For the first case use $p-1\ge 2r$ and $D^r\equiv0\bmod p$.
For the second case use $D\equiv0\bmod p^2$, including $p=2$.
After division by $p$ the matrix reduces to the identity plus a
nilpotent modulo $p$. Consequently $v_p(\det N_p(B))=l$.
The geometric sum factorization
\[
                N_{p^e}(M)=\prod_{i=0}^{e-1} N_p(M^{p^i})
\]
gives determinant valuation $el$. The finite cokernel on $\ZZ^l$
has that $p$-part in its order and surjects onto the cokernel on
$C$. The latter is a $p$-group and has the same size as the kernel
on $C$. Thus its order is at most $p^{el}\le m^r$.
The divided matrix above was needed only for its determinant on
the free group.
\end{proof}

\subsection{Choosing representatives at large primes}

If $p>2r+1$ each $x\in P$ has a representative in $Q_P$ of
$p$-power order. Indeed take a power of any representative whose
exponent is divisible by its prime-to-$p$ order part and congruent
to $1$ modulo $\ord(x)$. The two congruences are compatible.
Consequently a representative whose action on $C/pC$ has
$p$-power order exists. Every representative is a left translate
of the common $q(x)$ by $S$. The inactive product $S_0$ acts
trivially, so we can take the first left adjustment by an element
of $S_1$ with the required action, using the tried active order.
The resulting choice is equivariant within the trial.
Lemma~\ref{lem:norm} and Theorem~\ref{thm:gen} bound the joint number
of normalized lifts by $\prod_x\ord(x)^r=n^{O_r(1)}$.

\subsection{Small primes and the direction of elimination}

For $p\le 2r+1$ consider the image $B$ of $Q_P$ in the automorphism
group of $C/p^2C$, and the image $B_0$ of $S$. We have $B_0\lhd B$
and an induced map
\[
                  \xi:P\longrightarrow B/B_0.
\]
Its image has size bounded in terms of $r$ alone, because
$|C/p^2C|\le p^{2r}$. We shall allow unrestricted lifts for a
bounded set of exceptional generators. Every other generator will
be modified to lie in $\ker \xi$.

Take a generating family with its rounds as in
Theorem~\ref{thm:gen}. Read the rounds from \emph{last to first}.
At a round add an inclusion-minimal subset of its generators whose
images, with those already selected, generate all images from that
round and later rounds. Try all choices and orderings of the selected
generators. Their total number in any trial is at most
$\log |B/B_0|$. Indeed an inclusion-minimal choice at a given
round increases the subgroup order by a factor at least two for
each newly adjoined generator in any order. If some addition did
not enlarge the subgroup, that generator could be omitted. Thus
one may enumerate all ordered subsets of the original list up to
this bounded size and test the selection rule.

Keep the selected generators unchanged, use the common
representatives $q(x)$, and allow all their lifts. For an
unselected $x\in X_\nu$ let $w$ be a word in selected generators
from its own or later rounds with $\xi(w)=\xi(x)$. Use the shortest
positive word with ties resolved by the tried ordering, allowing
the empty word. Here $w$ also denotes its value in $P$. Replace
$x$ by $y=xw^{-1}$. This maintains generation since the selected
generators are retained. Crucially $w\in H_\nu$, so
\[
              y\in H_\nu,\qquad \ord(y)\mid p^{j_\nu}.
\]
An elimination in the opposite direction could involve earlier
rounds for which that exponent bound is unavailable.

Since $\xi(y)=1$, some left adjustment of $q(y)$ by $S$ acts
trivially on $C/p^2 C$. As $S_0$ acts trivially, take the first
such adjustment by $S_1$. Apply the second case of
Lemma~\ref{lem:norm} to this representative. Omit identities and
merge duplicates, retaining the unrestricted convention for a
selected generator in the event of a coincidence. All choices
can be made in the tables. The joint number of lift choices is
bounded by
\[
          |C|^{O_r(1)}
          \,2^{\,r\sum_\nu |X_\nu|j_\nu\log p}=n^{O_r(1)}.
\]
The budget survived because the estimate of
Theorem~\ref{thm:gen} was established for whole round subgroups.

\subsection{The resulting comparison and canonical model}

Use Lemma~\ref{lem:dictionary} with $C$ named pointwise,
the chosen section values $s(t)$ named by their positions in $S$,
and the generator lifts named by their \emph{actual} quotient
representatives after adjustment. Include the chosen active order
and the set of those representatives. Use the set of records over
all allowed trials. Equality of a pair of dictionary records gives
a group isomorphism fixing the kernel pointwise with the prescribed
action on the quotient, since the named quotient elements together
with $S$ generate $Q_P$. Conversely such an isomorphism carries
each permitted choice of data to a permitted choice in the other
family. This includes the word sections on active factors, because
the generating pair and the words are fixed in the simple model,
and the choices of $w$ since they use only tried orders and the
action table. Thus Proposition~\ref{prop:restricted} holds for the
new records. Transfer again recovers the global classes.

Canonize the combined object of module types, tables and coefficient
records along with the quotient, exactly as in
Section~\ref{sec:central}. After the quotient is ordered, take the
first action table in each type according to the resulting quotient
order and the ordered additive model. Sort types and take the
required number of copies. Additive identifications realizing these
tables were among the enumerated choices, so we can transport the
input module to this ordered model $A_0$. The sets $U_i$ in the
ordered coordinates are canonical by the same argument as for
central radicals, using the matched tables for their actions.
Apply Corollary~\ref{cor:complete} and use the multiplication
\eqref{eq:mult} with this action and the canonical class
representative. The witness and the full coset are obtained as
before. The bounds on $|C|^r$ tables, $|A|^r$ images and the
normalized lift counts give polynomial time for fixed $r$.
This proves Theorem~\ref{thm:rank}.

\section{Adding large summands with split projection}\label{sec:large}

The additive rank hypothesis has two functions. It allows a short
list of all additive identifications with a fixed model, and it
bounds the number of joint choices in the extension record. When
the extension class has zero projection on a collection of summands
the second difficulty disappears there. Character groups provide
another solution to the first.

\begin{theorem}\label{thm:large}
Fix positive integers $r,d$. Suppose the solvable radical $A$ is
abelian and $A=B\oplus C$ as a $Q$-module, with the following
properties.
\begin{enumerate}
\item The indecomposable summands of $B$ have additive generator
number at most $r$. Every indecomposable summand of $C$ has
additive generator number greater than $r$ and is generated by at
most $d$ elements as a $Q$-module.
\item For some such decomposition, the projection of the extension
class to $H^2(Q,C)$ is zero.
\end{enumerate}
These conditions can be recognized in polynomial time. There is
a deterministic $n^{O_{r,d}(1)}$-time algorithm returning a
canonical table, a witnessing labeling and generators of the
automorphism group.
\end{theorem}

The chosen copies $B,C$ in $A$ need not be characteristic.
Their module isomorphism types and the distinction between their
indecomposable types are intrinsic. In particular this includes
split extensions by direct sums of cyclic modules of unbounded
additive rank. A nonzero class may remain on the small summands.

\subsection{Recognition and changes of splitting}

Set $l=\max(r,d)$. On a current remainder enumerate tuples of
length at most $l$ and close each tuple under addition and the
action of $Q$. This finds the candidate module spans in polynomial
time with $l$ fixed. Test whether each admits an equivariant
retraction by solving the linear congruences on images of additive
generators, including the requirement that the map fix the span.
Choose a smallest nonzero successful span and continue with the
kernel. Each chosen span is indecomposable since the projection
onto a direct summand carries module generators to module
generators. The uniqueness argument of Section~\ref{sec:images}
justifies rejection if this fails. Check the two bounds of the
first condition on the resulting summands. Each check is elementary
by enumeration of bounded tuples and calculation of the respective
spans.

For the decomposition just constructed, write the class as $(b,c)$.
The second condition is equivalent to existence of
\begin{equation}\label{eq:shear}
            u\in\Hom_Q(B,C)\qquad\text{with}\qquad u_* b=c .
\end{equation}
Indeed such a map permits the shear $(x,y)\mapsto(x,y-u(x))$.
Conversely changing to a splitting with the required property and
identifying the two abstract summands with their original models
yields an automorphism of $B\oplus C$. Its lower right block
$v:C\to C$ is invertible by Lemma~\ref{lem:local}, since no
indecomposable type is shared by $B$ and $C$. If $w$ is the
lower left block, the transformed lower component is
$w_*b+v_*c=0$. This proves \eqref{eq:shear} with $u=-v^{-1}w$.
Testing \eqref{eq:shear} only requires linear congruences after
adjoining variables for the correcting cochain. Apply the shear
and a section change to obtain a representing cocycle $(f_B,0)$.

For two such normalized extensions, a fixed quotient comparison
lifts if and only if it admits both a module isomorphism on $B$
matching its class and a module isomorphism on $C$. For necessity,
in any compatible isomorphism the two diagonal blocks are
isomorphisms by the same disjoint-type argument, after identifying
corresponding modules. The first component of the transformed
class uses only the upper left block. For sufficiency take the
direct sum of the two isomorphisms and use \eqref{eq:lift}.
In particular the criterion is independent of the shear chosen.
Off-diagonal automorphisms still have to be included when computing
the full coset.

\subsection{Character lists for unmarked modules}

Let $M$ be an indecomposable summand of $C$. For each ordered
generating $d$-tuple $v=(v_1,\ldots,v_d)$, with zeros allowed for
padding, form
\[
  \mathcal C(M,v)=
     \left\{(\chi(qv_j))_{q\in Q,\ 1\le j\le d}:
                    \chi\in\Hom_{\ZZ}(M,\QQ/\ZZ)\right\}.
\]
Values are exact fractions modulo one in the interval $[0,1)$.
A row consists of triples of a quotient word, a slot $j$ and a
fraction. Use sets of triples so that no unchosen ordering of $Q$
enters the object. These lists have polynomial size. There are at
most $|M|^d$ tuples and exactly $|M|$ characters per tuple, obtained
from cyclic coordinates. The evaluation maps are injective on
characters because the $qv_j$ generate additively.

\begin{lemma}
A quotient isomorphism matches the sets of character lists over all
tuples precisely when the two modules correspond under that
isomorphism. After the quotient has been ordered, such a set
determines a canonical module table and a witnessing module
isomorphism in polynomial time.
\end{lemma}

\begin{proof}
After identifying quotients let $F$ be free abelian on
$Q\times[d]$, with $Q$ acting by left translation. Send $(q,j)$
to $qv_j$ to obtain a surjection $F\to M$. Its kernel is the
intersection of the kernels of the rows in $\mathcal C(M,v)$,
viewed as functions extended linearly to $F$. This follows since
characters separate points, as can be seen on each cyclic
coordinate. Matching even one pair of lists therefore realizes
both modules as the same quotient of $F$ with its action.
Conversely a module isomorphism carries tuples to tuples and pulls
back all characters, proving the equality of the whole sets.

For the constructive assertion, sort the rows of each list in the
common order of $Q\times[d]$ and take the least sorted list.
Regard its columns as vectors in a product of copies of $\QQ/\ZZ$.
Their additive span is isomorphic to $M$ by the kernel argument.
It can be enumerated by closure since its order is $|M|$.
The action sends the column $(q,j)$ to $(xq,j)$ for $x\in Q$,
well defined on the span because the relations are $Q$-invariant.
Sort the vectors by their fraction coordinates. Retaining one
generating tuple that gave the least list provides a witness,
either by evaluation of the sorted characters or by matching the
chosen generators. All denominators divide the exponent of $M$.
\end{proof}

\subsection{Assembly with the small summands}

Use a single nested object on the same $V$ as before. In the
small-summand part include the module and class records of
Section~\ref{sec:rank} for $(B,f_B)$. Its extension has order
$|B||Q|\le n$. In the large-summand part include the multiset,
over indecomposable copies, of the sets of character lists. Encode
multiplicities by fixed integer tags. Both parts must use the same
atom labeling, which forces a single quotient comparison. By the
preceding two subsections this is exactly the comparison needed for
the whole normalized extension.

After canonization construct the ordered models $Q_0$ and $B_0$
and the canonical cocycle $f_*$ on $B_0$ as before. Order the
large models obtained from the character lists and repeat each
according to multiplicity to obtain $C_0$. The table given by
\eqref{eq:mult} for the direct sum action and cocycle $(f_*,0)$
is canonical. Compose the initial normalization, the collected
witnesses of the module reconstructions and the final section
correction to obtain a labeling. Alternatively, use
Proposition~\ref{prop:fixed} on the induced quotient map.
For automorphism generators use that proposition on the
\emph{whole} radical for each branch, including the identity
on the quotient. Thus no off-diagonal maps are dropped. Repeating
the assembly of Section~\ref{sec:central} proves
Theorem~\ref{thm:large}.

\begin{example}
Let $Q=A_5^m$ and let $M$ be the external tensor product over
$\FF_7$ of the deleted permutation modules from its $m$ factors
on five letters. Each four-dimensional deleted permutation module
is absolutely irreducible. Indeed over an algebraic closure the
permutation module is semisimple since $7$ does not divide $60$,
and its commuting algebra has dimension two by double transitivity.
The constant submodule splits off once, leaving an irreducible
complement. The commuting algebra of the external tensor product
over the algebraic closure is the tensor product of the commuting
algebras, as is seen by imposing the commutation equations for
one factor at a time. It is one-dimensional. Since the product
group also has order prime to $7$, the same semisimplicity argument
proves absolute irreducibility of $M$. It is generated by any
nonzero vector as a module but has additive rank $4^m$.

The split group $M\rtimes Q$ has solvable radical $M$. Taking
its direct product with the perfect double cover $\mathrm{SL}_2(5)$
of $A_5$ adds a central summand of order two carrying a nonzero
extension class. Indeed a split central double cover would have
a nontrivial abelian quotient. The new radical quotient is
$Q\times A_5$, which has trivial solvable radical. Thus for fixed
$r=d=1$ one obtains both an unbounded additive rank on an
indecomposable summand and a nonsplit component.
\end{example}

\section{Simultaneous canonization over a common quotient}\label{sec:tuple}

A feature of the coefficient construction is that it permits the
same change of kernel coordinates to be imposed on many extensions.
Here the distinctions between the fixed indexing of the extensions,
the common coefficient group and the movable quotient all matter.
We describe an application in which the number of extensions is
part of the input.

\begin{definition}
A marked list consists of table groups $A,Q,G_1,\ldots,G_t$ and
exact sequences
\[
              1\longrightarrow A\xrightarrow{\iota_h}G_h
                \xrightarrow{\beta_h}Q\longrightarrow1
                \qquad(1\le h\le t),
\]
with $t\ge1$, where $A$ is abelian and all the actions on $A$
induced by the identifications are the same. The sequences are
ordered. A comparison with another list consists of isomorphisms
$u:A\to A'$, $\gamma:Q\to Q'$ and $\phi_h:G_h\to G'_h$ satisfying
\[
          \phi_h\iota_h=\iota'_h u,\qquad
          \beta'_h\phi_h=\gamma\beta_h
                   \quad\text{for every }h .
\]
A canonical list gives ordered tables and the maps of all the
sequences, identical on equivalent inputs and equivalent to
the input.
\end{definition}

The action condition is imposed within each list. Equivariance
between actions is required under the same $u,\gamma$ in every
slot. The corrections of the sections in different slots are
independent. The output coset, when requested, can be represented
on the disjoint union of the underlying sets, keeping each slot
distinguished.

\begin{theorem}\label{thm:tuple}
Suppose $\Rad(Q)=1$ and the common $Q$-module $A$ satisfies the
bounded additive rank condition of Theorem~\ref{thm:rank}, for fixed
$r$. A canonical marked list, a witness and automorphism generators
can be obtained in time polynomial in the total input size, with
no restriction on $t$.
\end{theorem}

\begin{proof}
Use $n=|A||Q|$. The structural operations on $Q$, including all
simple identifications, are carried out once. Choose sections
in the separate sequences and let
\[
                b=(b_1,\ldots,b_t)\in H^2(Q,A)^t
\]
be the tuple of classes. For each model summand $M_i$ with a
particular action table take the subgroup
\[
 U_i^{(t)}(b)=
   \left\{(\lambda_*b_1,\ldots,\lambda_*b_t):
                           \lambda\in\Hom_Q(A,M_i)\right\}.
\]
A \emph{single} map $\lambda$ is used across the tuple. Consequently
there are at most $|A|^r$ distinct vectors, including the zero
vector. We do not form the product of independent image sets.
Use an ordered tuple of the earlier global class objects for an
element of $U_i^{(t)}$. The different slots use the same simple
positions and may choose their own Sylow and section data within
their own objects. Their position permutations are shared when
the full object is compared.

The functor $M\mapsto H^2(Q,M)^t$ remains additive and maps
a coefficient homomorphism to its coordinatewise action.
Equations~\eqref{eq:rows} and \eqref{eq:W} hold with component
vectors in place of component classes. The proof of
Lemma~\ref{lem:correction} uses exactly this additivity and the
independence of the rows into the indecomposable copies. In
particular a correction in $W_i$ for the new functor is realized
by one row across \emph{all} $t$ slots. Thus the joint image sets
characterize the orbit of $b$ under one coefficient automorphism.
The basis selection in Corollary~\ref{cor:complete} chooses a
canonical tuple after the common quotient and coefficient models
are ordered.

Use the resulting cocycles in \eqref{eq:mult} on separate copies
of $A_0\times Q_0$. The canonical maps are $a\mapsto(a,1)$ and
$(a,x)\mapsto x$. Choose one witnessing coefficient automorphism
using the tuple row correction, and take the section corrections
from \eqref{eq:lift} in each slot. The automorphism generators
over a fixed quotient map are obtained by the elementary procedure
of Section~\ref{sec:fixed}, now imposing $u_*b_h=b_h$ for every
$h$. The additive correction variables are separate for each
$h$. Over the identity on the two endpoints one takes the product
of the groups of one-cocycles, generated by their individual
slot generators. The construction of the quotient cosets and
their lifts in Section~\ref{sec:central} applies unchanged.

All systems have polynomial size in $t,n$. The number of atoms
is still $k$. For each of the polynomially many image vectors,
the size of its record is the sum of the sizes for its ordered
components plus their list of references. No enumeration of joint
lift choices across slots is made. The bit bound is therefore
$(tn)^{O_r(1)}$.
\end{proof}

\subsection{An example in which the joint images matter}

Here is a family giving a direct check on the last theorem and on
the role of the outer action. Fix a prime $p$, a positive integer
$b$, and a nonabelian finite simple group $T$. Put
\[
      P=(C_p)^b,\qquad S=T^{P},\qquad Q=S\rtimes P,
\]
where $P$ translates the positions of the direct power in its
regular action. The centralizer of $S$ in $Q$ is trivial. Indeed
an element centralizing $S$ must fix each position and hence
lie in $S$, which is centerless. The intersection of any solvable
normal subgroup with $S$ is trivial by the simple projections.
Such a subgroup then centralizes $S$ by the commutator inclusion,
so $\Rad(Q)=1$. The subgroup $S$ is minimal normal in $Q$ by
transitivity, and any other minimal normal subgroup would
centralize it. Consequently the outer action of $Q/\Soc(Q)$ has
a single orbit of length $p^b$ and this quotient requires $b$
generators.

The nonsplit central extension
$C_{p^2}\times(C_p)^{b-1}\to P$ obtained by reduction on the first
coordinate has kernel $C_p$. Its class pulls back along $Q\to P$
to a nonzero element $z\in H^2(Q,C_p)$ since the copy of $P$
in $Q$ is a section. Nonsplitting over $P$ follows already on
the first cyclic factor, whose generator has no lift of order $p$.
Use the trivial $Q$-module $A=C_p^2$. Denote by $e_1z$ and $e_2z$
the classes obtained by inclusion in the two coordinates. Compare
the two marked lists with pairs of classes
\[
                   (e_1z,e_1z)\qquad\text{and}\qquad(e_1z,e_2z).
\]
In each individual slot the extensions are isomorphic after
changing kernel coordinates, even over the identity of $Q$.
The two image sets for the single target $C_p$, if computed
separately in the two slots, are both the line spanned by $z$.
The joint image in the first list is the diagonal in that line
squared, of dimension one. In the second list it has dimension
two. Even a change of quotient cannot match these dimensions.
Thus the two lists are inequivalent. This example uses central
radicals and unbounded permutation orbit lengths simultaneously.

\section{Scope and further questions}

Three features of the proof deserve emphasis. First, multiplicity
of an indecomposable module does not require a list of bases for
its entire isotypic component. The rows in \eqref{eq:images}
are chosen independently into one target. The local endomorphism
quotients in \eqref{eq:W} determine exactly which choices remain
essential to invertibility. Second, the potentially large family
of words attached to a group element enters through a recursion
with at most a quadratic number of states per extension table.
Third, the use of a Sylow subgroup depends on the individual
coefficient prime. Trying to choose one list of outer generators
for all primes simultaneously is unnecessary.

For general abelian radicals two obstacles remain for this
canonization method. First, an indecomposable with large additive
rank need not have a short tuple of module generators. Second,
even a cyclic module of large additive rank can have a nonzero
extension class which cannot be removed by \eqref{eq:shear}.
The character list then captures the module but omits the marked
cohomology class. A useful further question is whether the
restriction encoding can incorporate such a class while preserving
the logarithmic number of atoms. The calculation in
Lemma~\ref{lem:norm} explains one difficulty. Its exponent depends
on the additive rank, which reappears in the total number of
choices for lifts.

The distinction between the input table and a short presentation
is also material. Several steps use the full list of elements,
and in particular a cost polynomial in a coefficient prime is
allowed here. No corresponding bound for permutation generators,
black-box groups or groups given by presentations follows from
these arguments.

\end{document}